\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[letterpaper,left=0.93in,right=0.93in,top=0.78in,bottom=0.81in,footskip=0.38in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{xcolor,tikz}
\definecolor{accent}{HTML}{175D65}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent]{hyperref}
\hypersetup{pdftitle={An elementary proof of Erdos's pentagon bound},pdfsubject={Extremal graph theory; Proofs and People research draft}}
\newcommand{\heading}[1]{\par\addvspace{6pt}\noindent{\large\bfseries #1}\par\nobreak}
\newcommand{\step}[1]{\textbf{#1}\enspace}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\Ccal}{\mathcal C}
\newcommand{\Mcal}{\mathcal M}
\newcommand{\eqend}{\hfill\(\square\)}
\begin{document}
\begin{center}
{\LARGE\bfseries An elementary proof of Erd\H{o}s's pentagon bound\par}
\vspace{5pt}
{\small Proofs and People \(\,\cdot\,\) AI-assisted research draft \(\,\cdot\,\) 26 November 2026}
\end{center}
\par\medskip{\small\noindent\textbf{Offered by Jonathan A. Noel, University of Victoria.} I am giving this draft away under \href{https://creativecommons.org/publicdomain/zero/1.0/}{\underline{CC0}}. If you check, develop and write up the proof, you are welcome to publish the resulting paper under your own names. A personal acknowledgement to me is optional. Please visit \href{https://proofsandpeople.org/\#P000058}{\underline{Proofs and People project P000058}} to join the team or volunteer to coordinate it.\par}\medskip

Take five independent sets of size \(m\) arranged around a circle and join every pair of vertices in consecutive sets. The resulting graph is triangle-free. A pentagon must go all the way around the five sets. Five steps of size \(+1\) or \(-1\) can return to the starting class only if all steps go in the same direction. Thus there are exactly \(m^5\) pentagons. Erd\H{o}s asked whether a triangle-free graph on \(5m\) vertices could have more.

\medskip
\textbf{Theorem} (Grzesik \cite{Grzesik} and Hatami et al.\ \cite{HHKNR}).
\textit{Let \(G\) be a triangle-free graph on \(n\ge1\) vertices. The number of unlabelled pentagons in \(G\) satisfies}
\[
                          N(C_5,G)\ \le\ (n/5)^5.
\]
\textit{Equality holds precisely when \(5\mid n\) and \(G\) is the complete blow-up of \(C_5\) with five parts of size \(n/5\).}

\heading{The problem and its proofs}
In his paper for the 1975 British Combinatorial Conference, Erd\H{o}s already described the question as old \cite{E75}. He posed it again in 1984 \cite{E84}. Gy\H{o}ri \cite{Gyori} nearly settled it by fixing a vertex of a pentagon and counting the choices for the opposite edge. His asymptotic upper bound was within a factor of \(1.03\) of the conjecture. F\"uredi refined the estimate to within a factor of \(1.001\) in an unpublished manuscript \cite{FS,HHKNR}.

In February 2011, Grzesik and, independently, Hatami, Hladk\'y, Kr\'al', Norine and Razborov posted sharp proofs using Razborov's flag algebras \cite{Grzesik,HHKNR,Raz}. The latter authors also determined the equality case and the integer maximum for all sufficiently large \(n\). Lidick\'y and Pfender \cite{LP} subsequently obtained the integer maximum for every \(n\). For \(n=5q+r\), \(0\le r<5\), it is \(q^{5-r}(q+1)^r\). For \(n\ge5\), the parts in an extremal blow-up differ in size by at most one. The sole additional extremal graph is the eight-vertex M\"obius ladder found by Michael \cite{Michael}. The argument here proves the displayed theorem and its equality case.

Pikhurko, Slia\v{c}an and Tyros \cite[Thm.~1.3]{PST} proved perfect stability for the pentagon problem. For odd \(k\ge7\), Grzesik and Kielak \cite{GK} gave a computer-free proof of the analogous bound \((n/k)^k\) for graphs with no shorter odd cycle. Gerbner and Palmer \cite{GP} survey these developments.

\heading{Where the counting argument gains}
At a suitable choice of vertex weights we will sample a random pentagon. Every vertex has zero, one, or two neighbours on it. On a balanced blow-up every vertex sees exactly two. Two counts of the same induced matching will account for vertices that see fewer.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,e/.style={draw=black!70,line width=.65pt},hi/.style={draw=accent,line width=2.1pt},pt/.style={circle,fill=black,inner sep=1.6pt},lab/.style={font=\small}]
 \begin{scope}[shift={(-2.35,0)}]
  \coordinate (v) at (0,.54); \coordinate (p) at (-.88,.05);
  \coordinate (x) at (-.57,-.83); \coordinate (y) at (.57,-.83);
  \coordinate (q) at (.88,.05); \coordinate (u) at (0,1.21);
  \draw[e] (v)--(p)--(x) (y)--(q)--(v);
  \draw[hi] (x)--(y) (u)--(v);
  \foreach \n in {v,p,q,x,y,u}{\node[pt] at (\n) {};}
  \node[lab,right] at (v){\(v\)}; \node[lab,right] at (u){\(u\)};
  \node[lab,left] at (p){\(p\)}; \node[lab,right] at (q){\(q\)};
  \node[lab,left] at (x){\(x\)}; \node[lab,right] at (y){\(y\)};
  \node[font=\small] at (0,-1.26){\(u\) sees only \(v\).};
 \end{scope}
 \begin{scope}[shift={(2.35,0)}]
  \coordinate (v) at (0,.40); \coordinate (p) at (-.88,-.03);
  \coordinate (x) at (-.57,-.83); \coordinate (y) at (.57,-.83);
  \coordinate (q) at (.88,-.03); \coordinate (j) at (0,.89); \coordinate (i) at (0,1.53);
  \draw[e] (v)--(p)--(x) (y)--(q)--(v) (p)--(j)--(q);
  \draw[hi] (i)--(j) (x)--(y);
  \foreach \n in {v,p,q,x,y,i,j}{\node[pt] at (\n) {};}
  \node[lab,right] at (i){\(i\)}; \node[lab,right] at (j){\(j\)};
  \node[lab,left] at (x){\(x\)}; \node[lab,right] at (y){\(y\)};
  \node[font=\small] at (0,-1.26){\(i\) misses the pentagon.};
 \end{scope}
\end{tikzpicture}
\end{center}
{\small\textbf{Figure 1.} The two heavy edges in each drawing induce \(2K_2\). On the left, \(uv\) and \(xy\) record a loss in the opposite-edge count at \(v\). On the right, \(ij\) has an endpoint missing the pentagon, and \(xy\) avoids every neighbour of its other endpoint.}

\newpage
\heading{Proof}
\step{Choose weights that are pentagon marginals.}
Let \(\Ccal\) be the set of pentagons. They are all induced, since a chord would form a triangle. Give the vertices nonnegative weights of sum \(5\), and write \(w(S)=\prod_{v\in S}w_v\), also writing \(w(H)=w(V(H))\). Choose a weighting that maximizes the continuous polynomial
\[
                             P=\sum_{C\in\Ccal}w(C).
\]
The uniform choice \(w_v=5/n\) shows that it suffices to prove \(P\le1\). If \(P=0\) we are done. Discard vertices of weight zero. Transferring a small weight in either direction between two remaining vertices shows that all partial derivatives of \(P\) agree. Since \(\sum_v w_v\partial_vP=5P\), their common value is \(P\).

Give \(C\in\Ccal\) probability \(w(C)/P\). Then \(\Prb(v\in C)=w_v\partial_vP/P=w_v\). In particular every remaining vertex lies on a pentagon. Put \(d_v=\sum_{u\sim v}w_u\). The neighbourhood \(N(v)\) is independent, so \(X_v=|N(v)\cap V(C)|\le2\). Write \(s_v=\Prb(X_v=1)\) and \(z_v=\Prb(X_v=0)\). By the marginal identity,
\begin{equation}
                 0<d_v=\E X_v\le2,\qquad 2-d_v=s_v+2z_v.             \label{deficit}
\end{equation}

\step{Count from a vertex and its opposite edge.}
Fix \(v\) and put \(d=d_v\). For an edge \(xy\) with both ends outside \(N(v)\), let \(a,b\) be the total weights of \(N(v)\cap N(x)\) and \(N(v)\cap N(y)\), respectively. These sets are disjoint. Put \(c=d-a-b\). Choosing \(p\) in the first set and \(q\) in the second produces the pentagon \(vpxyqv\) exactly once for this opposite edge. Thus
\begin{equation}
       \sum_{xy\text{ outside }N(v)}w_xw_yab=\partial_vP=P.           \label{root}
\end{equation}
Gy\H{o}ri's count bounds \(ab\) by \(d^2/4\). The following refinement retains the unused neighbours of \(v\).
\begin{equation}
                 1-\frac{4ab}{d^2}\ \ge\ \frac{c}{d}+\frac{4abc}{d^3}.       \label{slack}
\end{equation}
Indeed, \(4ab\le(d-c)^2\), and \((d-c)^2(d+c)\le(d-c)d^2\).

Sum \eqref{slack} over \(v,xy\) with weight \(w_vw_xw_y\). In the \(c/d\) term, the chosen vertex \(u\in N(v)\) misses \(x,y\). Thus \(uv,xy\) induce a matching, and each of its four vertices can play the role of \(v\). Writing \(\Mcal\) for all induced copies of \(2K_2\), the contribution is
\[
                             D=\sum_{M\in\Mcal}w(M)\sum_{i\in V(M)}\frac1{d_i}.
\]
In the \(abc\) term, \(p,q,u\) belong to three disjoint subsets of \(N(v)\). The vertex \(u\) misses \(p,q\) by triangle-freeness and misses \(x,y\) by definition. Conversely, a pentagon and a vertex \(u\) seeing it exactly once specify its unique neighbour \(v\), its opposite edge \(xy\), and all three choices. Therefore
\[
                  \sum_{v,xy}w_vw_xw_yabc=P\sum_u w_us_u .
\]
Let \(e=\sum_{xy\in E(G)}w_xw_y=\tfrac12\sum_vw_vd_v\). The total weight of edges outside \(N(v)\) is \(e-\sum_{u\sim v}w_ud_u\), because \(N(v)\) is independent. Summing this with weights \(w_v\) gives \(5e-\sum_v w_vd_v^2\). Now \eqref{root} and \(4/d_v^3\ge1/2\) give the first count.
\begin{equation}
       \sum_v w_v\left(\tfrac52d_v-d_v^2-\frac{4P}{d_v^2}\right)
                  \ \ge\ D+\tfrac{P}{2}\sum_v w_vs_v.                       \label{first}
\end{equation}

\newpage
\step{Count from a pentagon and an edge.}
For an edge \(f=ij\), put \(p_f=\sum_{C:\,f\in E(C)}w(C)/w(f)\). The sets \(N(i)\) and \(N(j)\) are disjoint. A vertex \(v\) opposite \(f\) lies outside both, and the total weight of pairs completing the pentagon at \(v\) is \(ab\le d_v^2/4\le1\). Hence
\begin{equation}
                              p_f\le5-d_i-d_j.                              \label{edge}
\end{equation}

Fix a pentagon \(C\) and an edge \(f\). We claim that
\[
 \#\{\text{endpoints of }f\text{ with no neighbour on }C\}
 \ \le\ \#\{g\in E(C):\,f,g\text{ induce a matching}\}.
\]
If exactly one endpoint misses \(C\), then both endpoints lie outside \(C\). The other endpoint sees at most two vertices on \(C\). The remaining vertices contain an edge, since a pentagon has independence number two. If both endpoints miss \(C\), all five edges qualify.

Sum the claim with weight \(w(C)w(f)\). On the left, an endpoint \(v\) contributes \(w_vd_v\) whenever it misses \(C\). On the right, fix an induced matching with edges \(f,g\). Choosing \(g\) as the cycle edge contributes \(w(M)p_g\), and choosing \(f\) contributes \(w(M)p_f\). This accounts also for cycles that meet an endpoint of the other edge. By \eqref{edge},
\[
  p_f+p_g\le\sum_{i\in V(M)}(\tfrac52-d_i)\le 2\sum_{i\in V(M)}\frac1{d_i},
\]
where \(d+2/d\ge2\sqrt{2}>5/2\). The resulting inequality is
\begin{equation}
                               P\sum_v w_vd_vz_v\ \le\ 2D.                   \label{second}
\end{equation}

\step{Combine the two counts.}
Equations \eqref{first} and \eqref{second} give a lower bound of \((P/2)\sum_v w_v(s_v+d_vz_v)\) for the left side of \eqref{first}. By \eqref{deficit}, \(z_v\le(2-d_v)/2\), so
\[
        s_v+d_vz_v=(2-d_v)(1-z_v)\ge \tfrac12 d_v(2-d_v).
\]
Collect the terms containing \(P\) to get
\begin{equation}
  P\sum_v w_v\left(\frac4{d_v^2}+\frac{d_v(2-d_v)}4\right)
             \le \sum_v w_v\left(\tfrac52d_v-d_v^2\right).                  \label{last}
\end{equation}
The coefficient on the left is positive. For each \(d=d_v\), AM--GM gives \(4/d^2+d/2+d/2\ge3\). The left coefficient minus the right coefficient is therefore
\[
                 \frac4{d^2}-2d+\tfrac34d^2
                   \ \ge\ 3-3d+\tfrac34d^2=\tfrac34(2-d)^2.
\]
This proves \(P\le1\).

\step{Equality.}
If \(P=1\), \eqref{last} forces \(d_v=2\) at every vertex of positive weight. Consequently every vertex sees exactly two vertices on every positive-weight pentagon. Fix one, index it modulo five, and put \(v\) in class \(i\) if it sees \(i-1,i+1\). Each class contains vertex \(i\) of the fixed pentagon. Edges can only join consecutive classes, since vertices in the same or distance-two classes share a neighbour. If \(t_i\) is the total weight of class \(i\), then \(2\le t_{i-1}+t_{i+1}\) for every \(i\). Both sides sum to \(10\). Thus each allowed edge is present, and the five equations give \(t_{i+4}=t_i\), so \(t_i=1\) for all \(i\). Applying this to the uniform weighting gives the stated equality case. The construction on the first page attains the bound. \eqend

\newpage
\heading{Origins of the argument}
The optimization over vertex weights is the Lagrangian of the \(5\)-uniform hypergraph whose edges are pentagons. It is in the tradition of Motzkin and Straus \cite{MS}. The equal-derivative condition is the equal-link lemma of Frankl and R\"odl \cite{FR}, also stated in Gruslys, Letzter and Morrison \cite[Lemma 3.1(i) and Eq.~(3.3)]{GLM}. For this particular problem, Siy \cite[Prop.~13]{Siy} credits F\"uredi with a cloning argument that nearly equalizes the numbers of pentagons through vertices of a finite extremal graph. Siy \cite[Prop.~16 and ref.~17]{Siy} attributes to Haxell and Skokan the degree bound \((2/5+o(1))n\) for extremal graphs with \(5\mid n\). The marginal calculation on page~2 gives its weighted analogue directly.

The opposite-edge count is Gy\H{o}ri's \cite{Gyori}. Davey, Hurley, de Joannis de Verclos, Kang and Volec \cite{Davey} also use the local product count \eqref{root} in their work with a maximum-degree constraint. The induced matching itself occurs explicitly as \(M_4\) in the sharp flag-algebra inequality of Hatami et al.\ \cite[Eq.~(6)]{HHKNR}. Their uniqueness proof uses \(M_4\) to rule out a vertex seeing a fixed pentagon exactly once. The five-class equality argument also appears in Lidick\'y and Pfender \cite[Lemma~3 and proof of Thm.~2]{LP}. The proposed simplification is the derivation of \(D\) from Gy\H{o}ri's unused neighbours in \eqref{slack} and the second count \eqref{second} controlling vertices that miss the pentagon altogether. The available accounts of F\"uredi's unpublished manuscript describe the bound and some of its ideas. The full manuscript would be needed for a closer comparison.

\begingroup
\fontsize{9.65}{11.35}\selectfont
\renewcommand{\refname}{References}

\endgroup
\end{document}